\documentclass[11pt]{amsart}

\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage[hidelinks]{hyperref}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Cl}{\mathrm{Cl}}
\newcommand{\Spin}{\mathrm{Spin}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\spn}{\operatorname{span}}
\newcommand{\Ifam}{I_2(n)}

\title[Projective Boundaries of Spinor Induction]{Projective Boundaries of Pseudo-Euclidean Spinor Induction in Rank Three}

\author{Daniele Corradetti}
\address{Grupo de F\'\i sica Matem\'atica, Instituto Superior T\'ecnico, Av. Rovisco Pais, 1049-001 Lisboa, Portugal}
\email{danielecorradetti@tecnico.ulisboa.pt}
\address{Departamento de Matem\'atica, Universidade do Algarve, Campus de Gambelas, 8005-139 Faro, Portugal}
\email{a55499@ualg.pt}


\begin{document}

\begin{abstract}
Dechant's spinorial induction shows that the even Clifford products of a
rank-three root system organize themselves into a rank-four root system, so
that the exceptional four-dimensional root systems are retrieved from the
geometry of three-dimensional space. In this work we investigate what remains
of this construction when the ambient quadratic form is deformed through
indefinite signatures and reaches the light cone. We introduce the projective
spinorial boundary of an analytic degeneration, show that its points always
exist and split into regular, isotropic idempotent, nilpotent and deferred
types, and prove that, at the walls of the reducible systems, where the form
loses rank, the boundary is organized by the Wedderburn splitting of the
degenerate even Clifford algebra.
For the reducible rank-three systems we obtain uniform formulas and an
explicit geometric picture: across one wall half of the induced
four-dimensional system survives as rotations while the other half becomes the
infinitesimal translations of the Euclidean plane, in a Clifford-algebraic
incarnation of the Inönü--Wigner contraction, whereas across the other wall
the rotations collapse onto the centre of a Heisenberg algebra.
Intriguingly, the irreducible systems admit no indefinite chamber at all, so
that the exceptional inductions appear as genuine phenomena of positive
definite geometry.
\end{abstract}

\maketitle

\section{Introduction and Motivation}

Reflection groups lie at one of the most fertile meeting points between
algebra and geometry. A root may be read as a vector, as a mirror, or as the
generator of a Clifford algebra; a product of two roots may be read as a
spinor, as a rotation, or as the trace of a hidden higher-dimensional
symmetry. This interchange of meanings is especially transparent in the
Clifford algebra of three-dimensional Euclidean space, whose even part is the
algebra of quaternions, and it has been exploited since the classical works on
quaternionic descriptions of finite reflection groups
\cite{Coxeter,Humphreys,DoranLasenby}.

The construction of Dechant brings this interplay to a remarkable conclusion
\cite{Dechant2013,Dechant2015,Dechant2016}. If one takes a rank-three root
system and multiplies its roots pairwise inside the Clifford algebra, the
resulting even elements are not a shapeless collection of spinors: they form a
root system of rank four. We recall the statement in the form that will be
used throughout this work.

\begin{theorem}[Dechant \cite{Dechant2013,Dechant2015,Dechant2016}]
\label{thm:dechant}
Let \(\Phi\subset\R^3\) be a root system of rank three with roots of unit
length, and let \(\Cl^+(3)\cong\HH\) be the even Clifford algebra of Euclidean
three-space, endowed with the norm \(N(x)=x\widetilde x\). Then the set of
products \(\alpha\beta\), with \(\alpha,\beta\in\Phi\), is a root system of rank
four in \((\Cl^+(3),N)\cong\R^4\). In particular,
\begin{equation}
A_3\longrightarrow D_4,\qquad
B_3\longrightarrow F_4,\qquad
H_3\longrightarrow H_4,
\label{eq:dechant-trinity}
\end{equation}
together with the reducible inductions \(3A_1\to 4A_1\) and
\(A_1\times\Ifam\to\Ifam\times\Ifam\).
\end{theorem}

The phenomenon is quite surprising, because the rank-four system is not
inserted from the outside: it is retrieved from the spinorial closure of the
rank-three one, and in this way the exceptional four-dimensional geometries of
\(D_4\), \(F_4\) and \(H_4\) appear as shadows of the Platonic solids
\cite{Dechant2013b,Dechant2017,Dechant2021}. The reducible inductions, which
we re-derive explicitly in Section~\ref{sec:reducible}, follow the same
pattern in a more elementary way.

A natural question is whether this spinorial mechanism belongs only to the
positive definite world, or whether it survives across real signatures. From
an algebraic point of view the question is legitimate, since Clifford algebras
exist for every quadratic form, degenerate ones included, and the even
subalgebras of the three-dimensional geometric algebras realize, according to
the signature, quaternions and split quaternions
\cite{CorradettiHurwitz,CorradettiComposition}, while degenerate forms give
their contractions. From a geometric point of
view the question is equally natural, because deforming a quadratic form
through its degenerate values is the classical mechanism of the Cayley--Klein
geometries and of the Inönü--Wigner contractions of Lie groups
\cite{InonuWigner,Gunn}. The answer, however, is subtle. If the quadratic
form is no longer definite, roots may become null, and a null vector is not
invertible in the Clifford algebra: it is no longer a versor and no longer
defines a reflection. The naive all-signature extension of
Theorem~\ref{thm:dechant} therefore fails. Nevertheless, the failure is not
amorphous. At the light cone the normalized spinorial products still admit
projective limits, and these limits enjoy a rigid idempotent--nilpotent
structure. The geometric regimes that emerge are summarized in
Table~\ref{tab:regimes}.

\begin{table}[h]
\centering
\small
\begin{tabular}{p{0.17\linewidth}p{0.25\linewidth}p{0.28\linewidth}p{0.18\linewidth}}
\toprule
Regime & Quadratic form & Spinorial object & Systems\\
\midrule
Definite chamber & positive definite & Dechant's rank-four root system in \(\HH\) & all rank three\\
Mixed chamber & indefinite, roots non-isotropic and reflection-closed & pseudo-root configuration of signature \((2,2)\) in split quaternions & reducible only\\
Radical wall & degenerate, null roots in the radical & regular and nilpotent strata, organized by the Wedderburn splitting & \(3A_1\), \(A_1\times\Ifam\)\\
Light-cone wall & nondegenerate, some roots null & regular, idempotent and nilpotent strata & \(A_3\), \(B_3\) (non-admissible)\\
\bottomrule
\end{tabular}
\caption{This table summarizes the geometric regimes of spinorial induction studied in the present work.}
\label{tab:regimes}
\end{table}

In this work we define the boundary object that replaces the induced root
system at the light cone, and we classify it for the rank-three walls that
arise from the finite Coxeter systems. The first result is that the boundary
always exists: for an analytic degeneration of roots and forms, the projective
class of every spinorial product has a limit, which is either an invertible
element, an isotropic idempotent, a nonzero nilpotent, or a \emph{deferred}
limit that is read at higher order in the degeneration parameter
(Propositions~\ref{prop:existence} and~\ref{prop:trichotomy}). The second
result is that the presence or absence of idempotents distinguishes two kinds
of walls: those where the form loses rank, which we call \emph{radical walls},
and those where the light cone is crossed by a nondegenerate form, which we
call \emph{light-cone walls} (Proposition~\ref{prop:walls}). The third result
is a uniform classification of the radical walls of reducible systems: if
\(d'\) root directions stay non-null and \(d''\) root directions fall into the
radical, the boundary has
\begin{equation}
\bigl(N_{\mathrm I},N_{\mathrm{II}},N_{\mathrm{III}},N_{\mathrm{IV}}\bigr)
=\Bigl(\tfrac{d'(d'+1)}{2},\;0,\;d'd''+\tfrac{d''(d''-1)}{2},\;d''\Bigr)
\label{eq:intro-counts}
\end{equation}
labelled pairs of regular, idempotent, nilpotent and deferred type, its
regular points live in a semisimple subalgebra and its nilpotent points in the
Jacobson radical of the degenerate even Clifford algebra
(Proposition~\ref{prop:orthogonal}).

The case \(A_1\times\Ifam\) is especially transparent and gives the main
geometric picture of this work (Propositions~\ref{prop:chambers}
and~\ref{prop:two-walls}). When the \(A_1\) axis becomes null, the \(2n\)
projective points of Dechant's induced system \(\Ifam\times\Ifam\) survive
bijectively: the first factor remains a circle of rotations, while the second
factor becomes a configuration of infinitesimal translations of the Euclidean
plane, and the even Clifford algebra undergoes the contraction
\(\mathfrak{so}(3)\to\mathfrak{e}(2)\) of Inönü and Wigner. When, instead,
the \(\Ifam\) plane becomes null, the circle of rotations collapses onto the
centre of a Heisenberg algebra and only \(n+2\) points remain. Finally, for the
irreducible systems \(A_3\), \(B_3\) and \(H_3\) there is no mixed chamber at
all: every nondegenerate form that keeps an irreducible root system
non-isotropic and reflection-closed is definite
(Proposition~\ref{prop:rigidity}). In this precise sense the exceptional
inductions \eqref{eq:dechant-trinity} are phenomena of positive definite
geometry, while the reducible ones extend across signatures and leave a rich
trace at the light cone.

To our knowledge, the behaviour of spinorial induction under change of
signature and degeneration of the quadratic form has not been investigated
before. Our results should be compared with two different traditions. On the
one side, reflection groups in indefinite signature are classical, from
Vinberg's theory of discrete reflection groups in hyperbolic and linear spaces
\cite{Vinberg1967,Vinberg1971} to the more recent study of the limit roots of
infinite Coxeter groups, which accumulate precisely on the isotropic cone of
the associated bilinear form \cite{HohlwegLabbeRipoll}. On the other side,
degenerate Clifford algebras have become a standard tool of plane-based
geometric algebra, where the even subalgebra of the degenerate signature
\((2,0,1)\) describes the Euclidean motions of the plane \cite{Gunn}. The
projective boundary introduced here sits between these two traditions: it
records what happens to finite reflection data, through their spinors, when
the form reaches its isotropic cone.

It is worth stating clearly what is not claimed. The boundary is not an
invariant of an abstract Coxeter type: it is attached to a labelled analytic
degeneration \((\Phi_t,Q_t)\), and different paths may produce different
boundaries. We classify the walls that arise from orthogonal (componentwise)
deformations of the reducible systems and the standard light-cone walls of
the irreducible ones, but we do not classify all analytic degenerations up to
equivalence.

The rest of this work is organized as follows. In Sec.~\ref{sec:clifford} we
recall the Clifford algebras of all real three-dimensional quadratic forms on
a single exterior algebra, define admissible root configurations and describe
the even subalgebras as a Cayley--Klein family. In
Sec.~\ref{sec:boundary} we define the projective spinorial boundary, prove its
existence and the null-product trichotomy, and distinguish radical walls from
light-cone walls. In Sec.~\ref{sec:reducible} we classify the radical walls of
the reducible rank-three systems and describe the contraction picture for
\(A_1\times\Ifam\). In Sec.~\ref{sec:irreducible} we prove the rigidity of the
irreducible systems and analyse their light-cone walls. In
Sec.~\ref{sec:reproducibility} we describe the computations that support the
tables, and finally, in Sec.~\ref{sec:conclusions}, we discuss our findings.

\section{Clifford Algebras across Signatures}
\label{sec:clifford}

In order to compare spinorial products for different quadratic forms, and in
particular to take limits when the form degenerates, we need all the Clifford
algebras involved to live on one and the same vector space. This is achieved
by the classical identification of Chevalley, which we recall in the first
part of this section. We then define the root configurations for which the
spinorial construction makes sense, and we describe the even subalgebras that
appear in dimension three as a single family of generalized quaternion
algebras.

\subsection{One exterior algebra, many Clifford products}

Let \(V\) be a real vector space of dimension three and let \(B\) be a
symmetric bilinear form on \(V\), possibly degenerate, with quadratic form
\(Q(v)=B(v,v)\). The Clifford algebra \(\Cl(V,Q)\) is the associative algebra
generated by \(V\) with the relation
\begin{equation}
v^2=Q(v)\,1,\qquad v\in V,
\label{eq:clifford-relation}
\end{equation}
so that \(vw+wv=2B(v,w)\) for all \(v,w\in V\). By a theorem of Chevalley, the
quantization map identifies \(\Cl(V,Q)\) with the exterior algebra
\(\Lambda V\) as a vector space, in such a way that the product of a vector
\(v\) with an element \(x\) reads \(vx=\iota_v x+v\wedge x\), where
\(\iota_v\) is the contraction with \(B(v,\cdot)\)
\cite{Chevalley,Meinrenken,Lounesto}. In particular, for two vectors one has
\begin{equation}
vw=B(v,w)+v\wedge w .
\label{eq:two-vectors}
\end{equation}
The quadratic form therefore enters the product of two vectors only through
its scalar part, while the bivector part \(v\wedge w\) does not depend on
\(Q\) at all. With a certain abuse of language, we shall write
\(\Cl(V,Q_t)\) for the exterior algebra \(\Lambda V\) endowed with the
Clifford product of the form \(Q_t\). If \(Q_t\) depends analytically on a
real parameter \(t\), so does the product, and limits as \(t\to0\) are taken
in the fixed finite-dimensional space \(\Lambda V\). The even part
\(\Lambda^+V=\Lambda^0V\oplus\Lambda^2V\) is four-dimensional and is a
subalgebra for every \(Q\). On it we have the reversion \(x\mapsto\widetilde
x\), which fixes scalars and changes the sign of bivectors, and the
\emph{spinor norm}
\begin{equation}
N(x)=x\widetilde x ,
\label{eq:spinor-norm}
\end{equation}
which in dimension three is always a scalar, as we shall verify in
\eqref{eq:norm-diagonal} below.

The first elementary observation that controls the whole story is the
following one.

\begin{lemma}[Invertibility of vectors]
\label{lem:invert}
A nonzero vector \(v\in V\subset\Cl(V,Q)\) is invertible if and only if
\(Q(v)\neq0\). In that case
\begin{equation}
v^{-1}=\frac{v}{Q(v)} .
\label{eq:inverse}
\end{equation}
\end{lemma}

\begin{proof}
If \(Q(v)\neq0\), the relation \eqref{eq:clifford-relation} gives
\(v\,(v/Q(v))=1\). If \(Q(v)=0\), then \(v^2=0\) and \(v\) is a nonzero
nilpotent element, which cannot be invertible.
\end{proof}

Thus the light cone is not only a metric object. It is the place where the
elementary Clifford generator ceases to be a versor, i.e., an invertible
product of vectors acting by twisted conjugation.

\subsection{Admissible root configurations}

Inspired by the Euclidean case, in which a root \(\alpha\) defines the
reflection \(v\mapsto-\alpha v\alpha^{-1}\), we now ask which finite sets of
vectors can play the role of a root system for an arbitrary nondegenerate
form. Lemma~\ref{lem:invert} already tells us that no root may be null; we
also want the reflections defined by the new form to permute the roots.

\begin{definition}
\label{def:configuration}
Let \((V,Q)\) be a real nondegenerate quadratic space. A finite subset
\(\Phi\subset V\) is a \emph{non-isotropic \(Q\)-root configuration} if
\(\Phi=-\Phi\), if \(\Phi\) spans \(V\), if \(Q(\alpha)\neq0\) for every
\(\alpha\in\Phi\), and if, for every \(\alpha\in\Phi\), the reflection
\begin{equation}
s^Q_\alpha(v)=-\alpha v\alpha^{-1}=v-2\,\frac{B(v,\alpha)}{Q(\alpha)}\,\alpha
\label{eq:pseudo-reflection}
\end{equation}
preserves \(\Phi\). We also say that \(Q\) is \emph{admissible} for \(\Phi\).
\end{definition}

The equality of the two expressions in \eqref{eq:pseudo-reflection} follows
from \eqref{eq:inverse} and from \(\alpha v\alpha=2B(v,\alpha)\alpha-Q(\alpha)v\).
This definition is deliberately stricter than simply placing a Euclidean root
system inside an indefinite vector space: the denominator in
\eqref{eq:pseudo-reflection} forces non-isotropy, and the preservation
condition forces the roots to remain a reflection configuration for the new
form. For every root we then put
\begin{equation}
\widehat\alpha=\frac{\alpha}{\sqrt{|Q(\alpha)|}},
\label{eq:normalized-root}
\end{equation}
and we call \emph{induced configuration} of \(\Phi\) the set of normalized
products \(\widehat\alpha\widehat\beta\), with \(\alpha,\beta\in\Phi\), inside
\((\Lambda^+V,N)\). In the Euclidean chamber this is exactly the set of
Theorem~\ref{thm:dechant}; in indefinite signature it is defined as long as
every root is non-isotropic.

\subsection{The even algebra as a Cayley--Klein family}
\label{subsec:cayley-klein}

It is worth describing the even algebras that appear in dimension three
explicitly, since all the boundary phenomena of this work take place inside
them. Let \(e_1,e_2,e_3\) be a basis of \(V\) that is orthogonal for \(B\), so
that \(Q=\mathrm{diag}(q_1,q_2,q_3)\) with \(q_i\in\R\), and write
\(e_{ij}=e_ie_j=e_i\wedge e_j\) for \(i\neq j\). From
\eqref{eq:clifford-relation} one finds
\begin{equation}
e_{12}^2=-q_1q_2,\qquad e_{13}^2=-q_1q_3,\qquad e_{23}^2=-q_2q_3,
\label{eq:bivector-squares}
\end{equation}
and the three bivectors anticommute. Writing an even element as
\(x=a+b\,e_{12}+c\,e_{13}+d\,e_{23}\), the cross terms of \(x\widetilde x\)
cancel and the spinor norm \eqref{eq:spinor-norm} becomes the diagonal
quadratic form
\begin{equation}
N(x)=a^2+q_1q_2\,b^2+q_1q_3\,c^2+q_2q_3\,d^2 .
\label{eq:norm-diagonal}
\end{equation}
Whenever all the \(q_i\) are nonzero, the elements \(e_{12}\) and \(e_{13}\)
generate a quaternion algebra with Hilbert symbol \((-q_1q_2,-q_1q_3)\), which is the
division algebra \(\HH\) for a definite form and the split algebra
\(M_2(\R)\) for a form of signature \((2,1)\) \cite{Lam,CorradettiHurwitz}.
The commutators of the bivectors,
\begin{equation}
[e_{12},e_{13}]=-2q_1\,e_{23},\qquad
[e_{12},e_{23}]=2q_2\,e_{13},\qquad
[e_{13},e_{23}]=-2q_3\,e_{12},
\label{eq:brackets}
\end{equation}
show that the Lie algebra \(\Lambda^2V\) runs through the classical
Cayley--Klein family as the \(q_i\) are switched off. We collect the relevant
cases in Table~\ref{tab:cayley-klein}.

\begin{table}[h]
\centering
\footnotesize
\setlength{\tabcolsep}{3pt}
\begin{tabular}{lllll}
\toprule
\((q_1,q_2,q_3)\) & \(\Lambda^+V\) & signature of \(N\) & Lie algebra \(\Lambda^2V\) & norm-one group\\
\midrule
\((1,1,1)\) & \(\HH\) & \((4,0)\) & \(\mathfrak{so}(3)\) & \(\Spin(3)\cong SU(2)\)\\
\((1,1,-1)\) & \(M_2(\R)\) & \((2,2)\) & \(\mathfrak{so}(2,1)\) & \(SL(2,\R)\)\\
\((1,1,0)\) & \(\Cl^+(2,0,1)\) & \((2,0)\), rank \(2\) & \(\mathfrak{e}(2)=\mathfrak{so}(2)\ltimes\R^2\) & double cover of \(SE(2)\)\\
\((1,0,0)\) & \(\Cl^+(1,0,2)\) & \((1,0)\), rank \(1\) & \(\mathfrak{heis}_3\) & \(\{\pm1\}\times\) Heisenberg\\
\((0,0,0)\) & \(\Lambda^+\R^3\) & \((1,0)\), rank \(1\) & abelian & \(\{\pm1\}\times\R^3\)\\
\bottomrule
\end{tabular}
\caption{Synoptic table of the even Clifford algebras of the real three-dimensional quadratic forms, up to the order and overall sign of the \(q_i\).}
\label{tab:cayley-klein}
\end{table}

The passage from the first to the third row is the contraction
\(\mathfrak{so}(3)\to\mathfrak{e}(2)\) of Inönü and Wigner \cite{InonuWigner},
and the passage from the second to the third row is the corresponding
contraction of \(\mathfrak{so}(2,1)\). In the third row the bivectors
\(e_{13}\) and \(e_{23}\) square to zero and commute, and they play the role of
infinitesimal translations of the Euclidean plane, exactly as in plane-based
geometric algebra \cite{Gunn}. In the fourth row a further contraction leaves
the Heisenberg algebra, with centre spanned by the bivector of the two null
directions. We then have a perfect analogy with the classical picture of
Cayley--Klein geometries, with the only difference that here the contraction
is driven by the roots that become null.

\section{Projective Boundary Systems}
\label{sec:boundary}

The preceding section tells us where the ordinary construction is valid. We
now define what is meant by its boundary. The key point is that normalized
generators may diverge, since \(\widehat\alpha=\alpha/\sqrt{|Q(\alpha)|}\)
blows up when \(Q(\alpha)\to0\), but projective classes of products may still
converge. In this section we show that they always do, and that the possible
limits are rigidly constrained by a small Clifford identity.

\subsection{Labelled analytic degenerations}

Since a wall is approached along a path, the boundary must be attached to a
path rather than to an abstract root system. The following definition fixes
the data we need.

\begin{definition}
\label{def:degeneration}
A \emph{labelled analytic degeneration} \((\Phi_t,Q_t)\) consists of an
analytic family \(B_t\) of symmetric bilinear forms on \(V\), defined for
\(t\) in an open interval around \(0\), with quadratic forms \(Q_t\), and of a
finite labelled family \(\Phi_t=\{\alpha_i(t)\}_{i\in I}\) of analytic curves
in \(V\), such that \(\alpha_i(0)\neq0\) for every \(i\) and such that, for
every \(t\neq0\) small enough, \(Q_t\) is nondegenerate and
\(Q_t(\alpha_i(t))\neq0\) for every \(i\). The form \(Q_0\) is the
\emph{wall}.
\end{definition}

We do not require \(Q_t\) to be admissible for \(\Phi_t\) when \(t\neq0\):
this generality will be needed in Section~\ref{sec:irreducible}, where the
irreducible systems are shown to reach the light cone only through
non-admissible forms. For an ordered pair \((i,j)\in I\times I\) we consider
the spinorial product
\begin{equation}
x_{ij}(t)=\alpha_i(t)\alpha_j(t)
=B_t\bigl(\alpha_i(t),\alpha_j(t)\bigr)+\alpha_i(t)\wedge\alpha_j(t)\in\Lambda^+V,
\label{eq:pair-product}
\end{equation}
where we used \eqref{eq:two-vectors}. For \(t\neq0\) the normalized product
\(\widehat\alpha_i(t)\widehat\alpha_j(t)\) differs from \(x_{ij}(t)\) by the
positive factor \(|Q_t(\alpha_i(t))Q_t(\alpha_j(t))|^{-1/2}\), so that both
define the same point of the projective space \(\PP(\Lambda^+V)\).

\begin{proposition}[Existence of boundary points]
\label{prop:existence}
Let \((\Phi_t,Q_t)\) be a labelled analytic degeneration. For every ordered
pair \((i,j)\) the product \(x_{ij}(t)\) is not identically zero, and the
projective limit
\begin{equation}
p_{ij}=\lim_{t\to0}\,\bigl[\widehat\alpha_i(t)\widehat\alpha_j(t)\bigr]
=\lim_{t\to0}\,\bigl[x_{ij}(t)\bigr]\in\PP(\Lambda^+V)
\label{eq:projective-limit}
\end{equation}
exists. It equals \([\alpha_i(0)\alpha_j(0)]\) whenever
\(\alpha_i(0)\alpha_j(0)\neq0\), and it equals the class \([1]\) of the
identity for every diagonal pair \(i=j\).
\end{proposition}

\begin{proof}
Suppose first that \(\alpha_i(t)\wedge\alpha_j(t)\) vanishes identically. Then
\(\alpha_j(t)=\mu(t)\alpha_i(t)\) with \(\mu(t)\neq0\) for small \(t\), since
\(\alpha_j(0)\neq0\), and the scalar part of \eqref{eq:pair-product} is
\(\mu(t)Q_t(\alpha_i(t))\), which does not vanish for small \(t\neq0\) by
Definition~\ref{def:degeneration}. Hence \(x_{ij}\) is never identically zero.
Being analytic, it admits an expansion
\(x_{ij}(t)=t^m\bigl(c_m+t\,r(t)\bigr)\) with \(c_m\in\Lambda^+V\) nonzero
and \(r\) analytic. For \(t\neq0\) we then have
\([x_{ij}(t)]=[c_m+t\,r(t)]\), and since the projection
\(\Lambda^+V\setminus\{0\}\to\PP(\Lambda^+V)\) is continuous, the limit
exists and equals \([c_m]\). If \(x_{ij}(0)\neq0\), then \(m=0\) and
\(c_0=\alpha_i(0)\alpha_j(0)\). If \(i=j\), then
\(x_{ii}(t)=Q_t(\alpha_i(t))\) is a nonzero scalar for \(t\neq0\), and its
class is constantly \([1]\).
\end{proof}

It is of paramount importance to notice that Proposition~\ref{prop:existence}
leaves no missing points. When the naive product \(\alpha_i(0)\alpha_j(0)\)
vanishes, the limit does not disappear: it is simply \emph{deferred} to the
first non-vanishing order of the degeneration, and for diagonal pairs it is
always the identity class.

\subsection{Null products and the boundary types}

We now isolate the small Clifford identity that makes the boundary rigid. It
is the algebraic source of all idempotent and nilpotent strata.

\begin{lemma}[Null-product identity]
\label{lem:null-product}
Let \(\alpha,\beta\in V\) and suppose that \(\alpha^2=0\). Then
\begin{equation}
(\alpha\beta)^2=2B(\alpha,\beta)\,\alpha\beta .
\label{eq:null-product}
\end{equation}
\end{lemma}

\begin{proof}
Since \(\beta\alpha=2B(\alpha,\beta)-\alpha\beta\), one obtains
\begin{equation}
(\alpha\beta)^2
=\alpha(\beta\alpha)\beta
=\alpha\bigl(2B(\alpha,\beta)-\alpha\beta\bigr)\beta
=2B(\alpha,\beta)\,\alpha\beta-\alpha^2\beta^2,
\label{eq:null-product-proof}
\end{equation}
and the last term vanishes because \(\alpha^2=0\).
\end{proof}

Inspired by the identity \eqref{eq:null-product}, we can sort the pairs of a
degeneration according to the behaviour of their limiting vectors with
respect to the wall.

\begin{definition}
\label{def:types}
Let \((\Phi_t,Q_t)\) be a labelled analytic degeneration with wall \(Q_0\),
and for a pair \((i,j)\) put \(\alpha=\alpha_i(0)\) and \(\beta=\alpha_j(0)\).
The pair is of
\begin{itemize}
\item \emph{type I (regular)} if \(Q_0(\alpha)\neq0\) and \(Q_0(\beta)\neq0\);
\item \emph{type II (idempotent)} if at least one of \(\alpha,\beta\) is
\(Q_0\)-null, \(\alpha\wedge\beta\neq0\) and \(B_0(\alpha,\beta)\neq0\);
\item \emph{type III (nilpotent)} if at least one of \(\alpha,\beta\) is
\(Q_0\)-null, \(\alpha\wedge\beta\neq0\) and \(B_0(\alpha,\beta)=0\);
\item \emph{type IV (deferred)} if at least one of \(\alpha,\beta\) is
\(Q_0\)-null and \(\alpha\wedge\beta=0\).
\end{itemize}
\end{definition}

The four types exhaust all pairs and are symmetric in \(i\) and \(j\). Note
that in type IV both vectors are null, since they are proportional. The
names are justified by the following statement.

\begin{proposition}[Boundary trichotomy]
\label{prop:trichotomy}
Let \((i,j)\) be a pair of a labelled analytic degeneration, with limiting
vectors \(\alpha,\beta\) and boundary point \(p_{ij}\).
\begin{enumerate}
\item If the pair is of type I, then \(p_{ij}=[\alpha\beta]\) and
\(\alpha\beta\) is invertible in \(\Cl^+(V,Q_0)\), with
\(N(\alpha\beta)=Q_0(\alpha)Q_0(\beta)\neq0\).
\item If the pair is of type II, then \(p_{ij}=[e]\), where
\begin{equation}
e=\frac{\alpha\beta}{2B_0(\alpha,\beta)}
\label{eq:idempotent}
\end{equation}
is an idempotent of \(\Cl^+(V,Q_0)\) with \(N(e)=0\).
\item If the pair is of type III, then \(p_{ij}=[\alpha\wedge\beta]\) and
\(\alpha\beta=\alpha\wedge\beta\) is a nonzero nilpotent with
\((\alpha\beta)^2=0\).
\item If the pair is of type IV, then \(\alpha\beta=0\) and \(p_{ij}\) is the
class of the first non-vanishing Taylor coefficient of \(x_{ij}(t)\); for a
diagonal pair it is \([1]\).
\end{enumerate}
Moreover \(p_{ji}=[\widetilde x]\) whenever \(p_{ij}=[x]\), so that the set of
boundary points is invariant under reversion.
\end{proposition}

\begin{proof}
In type I we have \(\alpha\beta\widetilde{(\alpha\beta)}=\alpha\beta\beta\alpha
=Q_0(\alpha)Q_0(\beta)\), so that \(\alpha\beta\) is invertible with inverse
\(\beta\alpha/(Q_0(\alpha)Q_0(\beta))\), and in particular it is nonzero; the
claim follows from Proposition~\ref{prop:existence}. In types II and III,
without any loss of generality \(\alpha\) is null, and
\(\alpha\beta=B_0(\alpha,\beta)+\alpha\wedge\beta\neq0\) by
\eqref{eq:two-vectors}. The identity \eqref{eq:null-product} gives
\(e^2=e\) in type II and \((\alpha\beta)^2=0\) in type III, where moreover the
scalar part vanishes. For the spinor norm of \(e\) we compute
\begin{equation}
e\widetilde e=
\frac{\alpha\beta\beta\alpha}{4B_0(\alpha,\beta)^2}
=\frac{Q_0(\beta)\,\alpha^2}{4B_0(\alpha,\beta)^2}=0 .
\label{eq:idempotent-isotropic}
\end{equation}
In type IV, \(\beta=\lambda\alpha\) with \(\alpha\) null, so that
\(\alpha\beta=\lambda\alpha^2=0\), and the description of \(p_{ij}\) is the
one of Proposition~\ref{prop:existence}. Finally, reversion is an
anti-automorphism fixing vectors, so that
\(x_{ji}(t)=\alpha_j(t)\alpha_i(t)=\widetilde{x_{ij}(t)}\), and the limits
correspond.
\end{proof}

We can now define the central object of this work.

\begin{definition}
\label{def:boundary}
The \emph{projective spinorial boundary} of a labelled analytic degeneration
\((\Phi_t,Q_t)\) is the finite set
\begin{equation}
\partial\Spin(\Phi_t,Q_t)=\bigl\{\,p_{ij}\;:\;(i,j)\in I\times I\,\bigr\}
\subset\PP(\Lambda^+V),
\label{eq:boundary-definition}
\end{equation}
stratified as \(\partial_{\mathrm I}\cup\partial_{\mathrm{II}}\cup
\partial_{\mathrm{III}}\cup\partial_{\mathrm{IV}}\) according to the type of
the pairs. It carries two kinds of numerical data: the number
\(N_\bullet\) of unordered pairs \(\{i,j\}\), repetitions allowed, of type
\(\bullet\), and the number \(P_\bullet=|\partial_\bullet|\) of distinct
boundary points of that type.
\end{definition}

The two counts are genuinely different, and both are meaningful. The pair
counts \(N_\bullet\) record the combinatorics of the labelled roots, while the
point counts \(P_\bullet\) record the geometry of the boundary as a subset of
projective space; many pairs may produce the same point, as it already
happens for the products of the roots of a dihedral system, which depend only
on the angle between the roots.

\begin{remark}
The adjective ``labelled'' is important. Without a chosen degeneration, an
abstract Coxeter type does not determine a unique boundary, since different
paths towards the same wall may produce different limits for the type~IV
pairs and, more generally, different walls. The construction is therefore a
boundary of a path, not a moduli space of all possible degenerations.
\end{remark}

The trichotomy has an immediate consequence that will organize the rest of
the paper: idempotents can only be produced when the light cone is crossed by
a nondegenerate form.

\begin{proposition}[Radical walls and light-cone walls]
\label{prop:walls}
Let \((\Phi_t,Q_t)\) be a labelled analytic degeneration and let
\(\alpha=\alpha_i(0)\) be \(Q_0\)-null.
\begin{enumerate}
\item If \(\alpha\) lies in the radical of \(B_0\), then every pair
\((i,j)\) is of type I\!I\!I or IV; in particular no idempotent is attached to
the label \(i\).
\item If \(B_0\) is nondegenerate and the limiting vectors
\(\{\alpha_j(0)\}_{j\in I}\) span \(V\), then there is a label \(j\) such that
\((i,j)\) is of type II.
\end{enumerate}
\end{proposition}

\begin{proof}
In the first case \(B_0(\alpha,\beta)=0\) for every \(\beta\), so that no pair
of type II can contain \(i\). In the second case \(\alpha\) is not in the
radical, hence there is a limiting vector \(\beta=\alpha_j(0)\) with
\(B_0(\alpha,\beta)\neq0\). Such a \(\beta\) is not proportional to
\(\alpha\), since \(B_0(\alpha,\lambda\alpha)=\lambda Q_0(\alpha)=0\), and the
pair \((i,j)\) is of type II.
\end{proof}

Accordingly, we call \emph{radical wall} a wall at which every null limiting
root lies in the radical of \(B_0\), and \emph{light-cone wall} a wall at which
\(B_0\) is nondegenerate and some limiting root is null. The reducible systems
of Section~\ref{sec:reducible} produce radical walls, while the irreducible
systems of Section~\ref{sec:irreducible} produce light-cone walls.

\section{Reducible Rank-Three Walls}
\label{sec:reducible}

The reducible rank-three systems are the first place where mixed signature is
not merely an obstruction. The reason is simple: different irreducible
summands may carry definite forms of opposite signs, and a wall is created
when one summand becomes null. In this section we first treat such
orthogonal walls in general, then we specialize to \(3A_1\) and to
\(A_1\times\Ifam\), for which we recover Dechant's induction on both sides of
the walls.

\subsection{Orthogonal walls}

Let \(\Phi=\Phi_1\sqcup\dots\sqcup\Phi_r\) be the decomposition of a finite
Euclidean root system into irreducible components, spanning the mutually
orthogonal subspaces \(V=V_1\oplus\dots\oplus V_r\), and let \(E_k\) denote
the Euclidean form restricted to \(V_k\) and extended by zero. A
\emph{componentwise degeneration} is a family
\begin{equation}
Q_t=\sum_{k=1}^r\lambda_k(t)\,E_k,
\label{eq:componentwise}
\end{equation}
with \(\lambda_k\) analytic and \(\lambda_k(t)\neq0\) for \(t\neq0\), together
with the fixed labelled set of root directions of \(\Phi\), one root for each
line. We denote by \(V''\) the sum of the components with \(\lambda_k(0)=0\),
by \(V'\) the sum of the others, by \(\Phi'\) and \(\Phi''\) the corresponding
roots, and by \(d'\) and \(d''\) the numbers of root directions in \(\Phi'\)
and \(\Phi''\). By construction \(V''\) is the radical of \(B_0\) and \(Q_0\)
is nondegenerate on \(V'\).

\begin{proposition}[Orthogonal walls]
\label{prop:orthogonal}
For a componentwise degeneration \eqref{eq:componentwise} of a finite root
system the following hold.
\begin{enumerate}
\item For every \(t\neq0\), the form \(Q_t\) is admissible for \(\Phi\), and
the reflections \(s^{Q_t}_\alpha\) coincide with the Euclidean ones.
\item Let \(J\) be the two-sided ideal of \(\Cl(V,Q_0)\) generated by
\(V''\). Then \(J\) is nilpotent, \(J^{\dim V''+1}=0\), and
\begin{equation}
\Cl^+(V,Q_0)=\Cl^+(V',Q_0|_{V'})\oplus J^+,
\label{eq:wedderburn}
\end{equation}
where the first summand is a semisimple subalgebra and \(J^+=J\cap\Lambda^+V\)
is the Jacobson radical of \(\Cl^+(V,Q_0)\).
\item The wall is a radical wall. The type I pairs are the pairs of
\(\Phi'\), and their boundary points lie in \(\PP(\Cl^+(V',Q_0|_{V'}))\);
there are no type II pairs; the type III pairs are the pairs of distinct
directions with at least one in \(\Phi''\), and their boundary points lie in
\(\PP(J^+)\); the type IV pairs are the diagonal pairs of \(\Phi''\), and
their boundary point is \([1]\).
\item The pair counts are
\begin{equation}
N_{\mathrm I}=\frac{d'(d'+1)}{2},\qquad
N_{\mathrm{II}}=0,\qquad
N_{\mathrm{III}}=d'd''+\frac{d''(d''-1)}{2},\qquad
N_{\mathrm{IV}}=d''.
\label{eq:orthogonal-counts}
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
For \(\alpha\in\Phi_k\) and \(v\in V\) we have
\(B_t(v,\alpha)=\lambda_k(t)E(v,\alpha)\) and
\(Q_t(\alpha)=\lambda_k(t)E(\alpha,\alpha)\), since the components are
mutually orthogonal for every \(E_l\). The factor \(\lambda_k(t)\) cancels in
\eqref{eq:pseudo-reflection}, so that \(s^{Q_t}_\alpha\) is the Euclidean
reflection, which preserves \(\Phi\); non-isotropy holds because
\(\lambda_k(t)\neq0\). This proves the first claim.

For the second claim we use the classical decomposition of the Clifford
algebra of an orthogonal sum as a graded tensor product
\cite{Lounesto,Porteous}. Since \(Q_0\) vanishes on \(V''\), we have
\(\Cl(V,Q_0)\cong\Cl(V',Q_0|_{V'})\,\widehat\otimes\,\Lambda V''\), and \(J\)
corresponds to \(\Cl(V',Q_0|_{V'})\,\widehat\otimes\,\Lambda^{\geq1}V''\). A
product of \(k\) elements of \(J\) lies in the part of exterior degree at
least \(k\) in \(V''\), which vanishes for \(k>\dim V''\). The quotient
\(\Cl^+(V,Q_0)/J^+\) is isomorphic to the even Clifford algebra of the
nondegenerate form \(Q_0|_{V'}\), which is semisimple, so that the nilpotent
ideal \(J^+\) is the Jacobson radical, and \eqref{eq:wedderburn} is the
corresponding splitting.

For the third claim, a root of \(\Phi'\) has
\(Q_0(\alpha)=\lambda_k(0)E(\alpha,\alpha)\neq0\), while a root of \(\Phi''\)
lies in \(V''=\rad B_0\). Pairs inside \(\Phi'\) are then of type I, and
their products lie in \(\Cl^+(V',Q_0|_{V'})\). By
Proposition~\ref{prop:walls} no pair is of type II. Two distinct directions
are never proportional, so a pair of distinct directions with at least one
root in \(\Phi''\) is of type III, and its product
\(\alpha\beta=\alpha\wedge\beta\) lies in \(J\). The remaining pairs are the
diagonal pairs of \(\Phi''\), which are of type IV with boundary point \([1]\)
by Proposition~\ref{prop:existence}. The counts \eqref{eq:orthogonal-counts}
follow by counting unordered pairs with repetition.
\end{proof}

In words, an orthogonal wall cuts the boundary along the Wedderburn splitting
\eqref{eq:wedderburn}: the regular points live in the semisimple part, which
is the even algebra of the surviving components, and the nilpotent points
live in the radical, which is generated by the components that have fallen
into the light cone. Idempotents never appear.

\subsection{The system \texorpdfstring{\(3A_1\)}{3A1}}

The simplest instance is \(3A_1\), with root directions \(e_1,e_2,e_3\). If
\(k\) of the three axes are degenerated, say by the diagonal family that
replaces \(k\) of the three entries of the Euclidean form with \(t\),
Proposition~\ref{prop:orthogonal} applies with \(d'=3-k\) and \(d''=k\). The
induced configuration of Theorem~\ref{thm:dechant} is
\(4A_1=\{\pm1,\pm e_{12},\pm e_{13},\pm e_{23}\}\), whose projective image
consists of four points, and it is easy to see that these four points are
exactly the boundary for every \(k\): the identity survives either as a
regular point or, when \(k=3\), as the deferred limit of the diagonal pairs,
while the bivectors become nilpotent one after the other. The resulting data
are collected in Table~\ref{tab:3a1}, where the last column refers to the
Lie algebra of Table~\ref{tab:cayley-klein}.

\begin{table}[h]
\centering
\small
\begin{tabular}{ccccccccl}
\toprule
\(k\) & \(Q_0\) & \(N_{\mathrm I}\) & \(N_{\mathrm{II}}\) & \(N_{\mathrm{III}}\) & \(N_{\mathrm{IV}}\) & \(P_{\mathrm I}\) & \(P_{\mathrm{III}}\) & \(|\partial\Spin|\), Lie algebra\\
\midrule
1 & \(\mathrm{diag}(1,1,0)\) & 3 & 0 & 2 & 1 & 2 & 2 & 4, \(\mathfrak{e}(2)\)\\
2 & \(\mathrm{diag}(1,0,0)\) & 1 & 0 & 3 & 2 & 1 & 3 & 4, \(\mathfrak{heis}_3\)\\
3 & \(0\) & 0 & 0 & 3 & 3 & 0 & 3 & 4, abelian\\
\bottomrule
\end{tabular}
\caption{Synoptic table of the \(3A_1\) projective boundary when \(k\) axes become null.}
\label{tab:3a1}
\end{table}

\subsection{Dechant's induction across the chambers of \texorpdfstring{\(A_1\times\Ifam\)}{A1 x I2(n)}}

Let \(\Ifam\), \(n\geq2\), lie in the plane spanned by \(e_1,e_2\), with roots
\begin{equation}
\alpha_k=\cos\frac{k\pi}{n}\,e_1+\sin\frac{k\pi}{n}\,e_2,\qquad
k=0,\dots,2n-1,
\label{eq:dihedral-roots}
\end{equation}
and let the \(A_1\) factor be the axis \(\pm e_3\); for \(n=2\) one recovers
\(3A_1\). The system has two irreducible components and therefore two
componentwise degenerations, which we call the \emph{axis family} and the
\emph{plane family},
\begin{equation}
Q^{\mathrm{ax}}_t=\mathrm{diag}(1,1,t),\qquad
Q^{\mathrm{pl}}_t=\mathrm{diag}(t,t,1).
\label{eq:two-families}
\end{equation}
For \(t>0\) both are Euclidean up to rescaling, while for \(t<0\) they have
signature \((2,1)\) and \((1,2)\), respectively. We first describe the induced
configuration on both sides of the walls.

\begin{proposition}[Induction in the definite and mixed chambers]
\label{prop:chambers}
Let \(t\neq0\) and let \(Q_t\) be either of the forms \eqref{eq:two-families}.
Then the induced configuration of \(A_1\times\Ifam\) consists of \(4n\)
elements and splits as \(\Pi_1\sqcup\Pi_2\), where \(\Pi_1\subset
\spn\{1,e_{12}\}\) and \(\Pi_2\subset\spn\{e_{13},e_{23}\}\) are two copies of
\(\Ifam\) in \(N\)-orthogonal planes. The form \(N\) is positive definite on
the plane of \(\Pi_1\) and has the sign of \(t\) on the plane of \(\Pi_2\).
Consequently, the induced configuration is closed under the \(N\)-reflections:
for \(t>0\) it is the root system \(\Ifam\times\Ifam\) of
Theorem~\ref{thm:dechant}, while for \(t<0\) it is a non-isotropic
pseudo-root configuration of type \(\Ifam\times\Ifam\) in
\((\Lambda^+V,N)\cong\R^{2,2}\).
\end{proposition}

\begin{proof}
We give the proof for the axis family; the plane family is reduced to it by
replacing \(e_{12}\) with \(e_{12}/|t|\), which has norm one by
\eqref{eq:norm-diagonal}. Since \(Q^{\mathrm{ax}}_t\) coincides with the
Euclidean form on the plane, the normalized products of two dihedral roots
are, by \eqref{eq:two-vectors},
\begin{equation}
\widehat\alpha_k\widehat\alpha_l=\cos\varphi+\sin\varphi\,e_{12},
\qquad \varphi=\frac{(l-k)\pi}{n},
\label{eq:rotors}
\end{equation}
which are \(2n\) elements of norm one in \(\spn\{1,e_{12}\}\), spaced by the
angle \(\pi/n\): a copy \(\Pi_1\) of \(\Ifam\). With
\(\widehat e_3=e_3/\sqrt{|t|}\), the products of a dihedral root with the axis
are
\begin{equation}
\widehat\alpha_k\widehat e_3=\frac{1}{\sqrt{|t|}}
\Bigl(\cos\frac{k\pi}{n}\,e_{13}+\sin\frac{k\pi}{n}\,e_{23}\Bigr),
\label{eq:translations}
\end{equation}
which are \(2n\) elements of \(\spn\{e_{13},e_{23}\}\) of norm
\(t/|t|=\mathrm{sgn}(t)\) by \eqref{eq:norm-diagonal}, again spaced by the
angle \(\pi/n\): a copy \(\Pi_2\) of \(\Ifam\). The products
\(\widehat e_3\widehat e_3=\mathrm{sgn}(t)\) and their opposites already
belong to \(\Pi_1\), and the products in the reverse order are the reverses of
the previous ones, which belong to the same sets. The two planes are
\(N\)-orthogonal by \eqref{eq:norm-diagonal}. An \(N\)-reflection along an
element of \(\Pi_1\) fixes the plane of \(\Pi_2\) pointwise and acts on the
plane of \(\Pi_1\) as a Euclidean reflection, while an \(N\)-reflection along
an element of \(\Pi_2\) fixes the plane of \(\Pi_1\) and acts on the plane of
\(\Pi_2\) as a Euclidean reflection, the sign of \(t\) cancelling in the
reflection formula. Both preserve \(\Pi_1\sqcup\Pi_2\).
\end{proof}

It is worth noting that, as \(t\) crosses zero, the induced configuration
does not change as a set of projective points: the products
\eqref{eq:rotors} do not depend on \(t\) at all, and the products
\eqref{eq:translations} depend on \(t\) only through a positive factor. What
changes is the spinor norm on the plane of \(\Pi_2\), which passes from
positive to negative through zero. This is precisely the situation in which
one expects the boundary to retain the full projective configuration.

\subsection{The two walls of \texorpdfstring{\(A_1\times\Ifam\)}{A1 x I2(n)}}

We are now in a position to describe the two walls of \(A_1\times\Ifam\),
i.e., the axis wall \(Q_0=\mathrm{diag}(1,1,0)\) and the plane wall
\(Q_0=\mathrm{diag}(0,0,1)\).

\begin{proposition}[Axis wall and plane wall]
\label{prop:two-walls}
Let \(n\geq3\).
\begin{enumerate}
\item At the axis wall, the boundary has
\begin{equation}
\bigl(N_{\mathrm I},N_{\mathrm{II}},N_{\mathrm{III}},N_{\mathrm{IV}}\bigr)
=\Bigl(\frac{n(n+1)}{2},\,0,\,n,\,1\Bigr).
\label{eq:axis-counts}
\end{equation}
Its \(n\) regular points are the classes of \eqref{eq:rotors}, its \(n\)
nilpotent points are the classes of \eqref{eq:translations}, and the deferred
point is \([1]\). Hence \(\partial\Spin\) coincides with the projective image
of the induced configuration \(\Ifam\times\Ifam\) of
Proposition~\ref{prop:chambers}, and its nilpotent stratum spans the
square-zero ideal \(J^+=\spn\{e_{13},e_{23}\}\) of infinitesimal translations
of \(\mathfrak{e}(2)\).
\item At the plane wall, the boundary has
\begin{equation}
\bigl(N_{\mathrm I},N_{\mathrm{II}},N_{\mathrm{III}},N_{\mathrm{IV}}\bigr)
=\Bigl(1,\,0,\,\frac{n(n+1)}{2},\,n\Bigr).
\label{eq:plane-counts}
\end{equation}
Its only regular point is \([1]\), and its \(n+1\) nilpotent points are the
class \([e_{12}]\) and the \(n\) classes \([\alpha_k\wedge e_3]\),
\(k=0,\dots,n-1\). Hence \(\partial\Spin\) has \(n+2\) points, the circle of
rotations \eqref{eq:rotors} having collapsed onto the class \([e_{12}]\), which
spans the centre of the Heisenberg algebra \(J^+=\spn\{e_{12},e_{13},e_{23}\}\).
\end{enumerate}
\end{proposition}

\begin{proof}
At the axis wall Proposition~\ref{prop:orthogonal} applies with \(d'=n\) and
\(d''=1\), which gives \eqref{eq:axis-counts}. The regular pairs are the pairs
of dihedral directions, whose products \eqref{eq:rotors} do not depend on
\(t\); together with their reverses they give the \(n\) classes of
\(\cos\varphi+\sin\varphi\,e_{12}\) with \(\varphi\in(\pi/n)\mathbb{Z}\)
modulo \(\pi\). The nilpotent pairs are the pairs of a dihedral direction
with the axis, whose products \(\alpha_k\wedge e_3\) are pairwise
non-proportional for \(k=0,\dots,n-1\). By \eqref{eq:brackets} with
\(q_3=0\), the bivectors \(e_{13},e_{23}\) commute, square to zero, and are
rotated by \(e_{12}\), which is the Lie algebra \(\mathfrak{e}(2)\).

At the plane wall Proposition~\ref{prop:orthogonal} applies with \(d'=1\) and
\(d''=n\), which gives \eqref{eq:plane-counts}. The only regular pair is the
diagonal pair of the axis, with point \([1]\), which is also the point of the
\(n\) deferred diagonal pairs of the plane. The products of two distinct
dihedral directions are \(\alpha_k\alpha_l=\sin\varphi\,e_{12}\) at the wall,
all in the class \([e_{12}]\), and the products of a dihedral direction with
the axis are the \(n\) classes \([\alpha_k\wedge e_3]\). By \eqref{eq:brackets}
with \(q_1=q_2=0\) and \(q_3=1\), the only nonzero bracket is
\([e_{13},e_{23}]=-2e_{12}\), which is the Heisenberg algebra with centre
\(\R e_{12}\). For \(n\geq3\) we have \(n+2<2n\).
\end{proof}

The two walls of the same system thus behave in opposite ways, and the
contrast is quite instructive. At the axis wall the boundary is
\emph{projectively faithful}: Dechant's induced system \(\Ifam\times\Ifam\)
survives point by point, the first factor as a circle of rotations in the
semisimple part \(\spn\{1,e_{12}\}\cong\mathbb{C}\) of the Wedderburn
splitting, the second factor as a configuration of \(n\) translation
directions in the radical. In the language of Table~\ref{tab:cayley-klein},
the dihedral symmetry of the second factor is transported from the rotations
of \(\Spin(3)\) to the translations of the Euclidean group of the plane, and
then on to the boosts of \(\Spin(2,1)\) on the other side of the wall. At the
plane wall, instead, the semisimple part shrinks to the scalars, all the
rotations \eqref{eq:rotors} other than the identity are projected onto the
single central direction \([e_{12}]\), and the boundary loses \(n-2\) points.
The data of both walls are collected in Table~\ref{tab:a1i2}.

\begin{table}[h]
\centering
\small
\begin{tabular}{lcccccc}
\toprule
Wall & \(Q_0\) & \((N_{\mathrm I},N_{\mathrm{II}},N_{\mathrm{III}},N_{\mathrm{IV}})\) & \(P_{\mathrm I}\) & \(P_{\mathrm{III}}\) & \(|\partial\Spin|\) & \(\Lambda^2V\)\\
\midrule
axis & \(\mathrm{diag}(1,1,0)\) & \(\bigl(\tfrac{n(n+1)}2,0,n,1\bigr)\) & \(n\) & \(n\) & \(2n\) & \(\mathfrak{e}(2)\)\\
plane & \(\mathrm{diag}(0,0,1)\) & \(\bigl(1,0,\tfrac{n(n+1)}2,n\bigr)\) & \(1\) & \(n+1\) & \(n+2\) & \(\mathfrak{heis}_3\)\\
\bottomrule
\end{tabular}
\caption{Synoptic table of the two walls of \(A_1\times\Ifam\), \(n\geq3\).}
\label{tab:a1i2}
\end{table}

\begin{remark}
If one works with the full signed root system instead of root directions, the
pair counts at the axis wall become \(n(2n+1)\), \(0\), \(4n\) and \(3\),
while the boundary points are unchanged, since \([(-\alpha)\beta]=[\alpha\beta]\)
in \(\PP(\Lambda^+V)\). Root directions are therefore the natural labels for
the boundary.
\end{remark}

\section{Irreducible Rank-Three Systems}
\label{sec:irreducible}

The irreducible systems behave in the opposite way. In spite of their richer
spinorial induction, they do not produce mixed chambers at all, because the
invariant form of an irreducible reflection group is rigid. In this section we
prove this rigidity in a coordinate-free way, and then we describe what the
standard coordinates see when the irreducible root sets are pushed, through
non-admissible forms, onto the light cone.

\subsection{Rigidity of the invariant form}

The following statement holds in every rank, and in rank three it applies to
\(A_3\), \(B_3\) and \(H_3\).

\begin{proposition}[Irreducible rigidity]
\label{prop:rigidity}
Let \(\Phi\subset V\) be an irreducible finite root system, i.e., a root
system that cannot be split into two nonempty mutually orthogonal subsets.
If \(Q\) is a nondegenerate quadratic form on \(V\) for which \(\Phi\) is a
non-isotropic \(Q\)-root configuration, then \(Q\) is definite.
\end{proposition}

\begin{proof}
Let \(W_Q\) be the group generated by the reflections \(s^Q_\alpha\),
\(\alpha\in\Phi\). Each of them permutes the finite set \(\Phi\), and an
element of \(W_Q\) fixing \(\Phi\) pointwise is the identity because \(\Phi\)
spans \(V\); hence \(W_Q\) embeds in the symmetric group of \(\Phi\) and is
finite. Averaging any Euclidean inner product over \(W_Q\) we obtain a
\(W_Q\)-invariant positive definite form \(g\). Each \(s^Q_\alpha\) is an
involution with \((-1)\)-eigenspace \(\R\alpha\) and \((+1)\)-eigenspace the
\(Q\)-orthogonal hyperplane of \(\alpha\); being \(g\)-orthogonal, its two
eigenspaces are \(g\)-orthogonal, so that \(s^Q_\alpha\) is also the
\(g\)-orthogonal reflection along \(\alpha\).

Suppose now that \(U\) is a \(W_Q\)-invariant subspace with \(0\neq U\neq V\),
and let \(U^\perp\) be its \(g\)-orthogonal complement. If a root \(\alpha\)
is not in \(U^\perp\), there is \(u\in U\) with \(g(u,\alpha)\neq0\), and
\(u-s^Q_\alpha(u)=2\,g(u,\alpha)\,g(\alpha,\alpha)^{-1}\alpha\) lies in \(U\),
so that \(\alpha\in U\). Hence \(\Phi\subset U\cup U^\perp\), and both
\(\Phi\cap U\) and \(\Phi\cap U^\perp\) are nonempty because \(\Phi\) spans
\(V\). Take \(\alpha\in\Phi\cap U\) and \(\beta\in\Phi\cap U^\perp\), and
consider the Euclidean reflection
\begin{equation}
s^E_\alpha(\beta)=\beta-2\,\frac{(\alpha,\beta)}{(\alpha,\alpha)}\,\alpha\in\Phi\subset U\cup U^\perp .
\label{eq:euclidean-witness}
\end{equation}
If \((\alpha,\beta)\neq0\), the vector \eqref{eq:euclidean-witness} has
nonzero components in both summands of \(V=U\oplus U^\perp\), which is
impossible. Therefore \(\Phi\cap U\) and \(\Phi\cap U^\perp\) are mutually
orthogonal for the Euclidean inner product, against the irreducibility of
\(\Phi\). We conclude that \(W_Q\) acts irreducibly on \(V\).

Finally, write \(B(v,w)=g(Av,w)\) with \(A\) a \(g\)-self-adjoint operator.
The invariance of both \(B\) and \(g\) gives \(Aw=wA\) for every \(w\in W_Q\).
By the spectral theorem \(A\) is diagonalizable with real eigenvalues, and
its eigenspaces are \(W_Q\)-invariant. By irreducibility there is only one
eigenvalue \(\lambda\), so that
\begin{equation}
B=\lambda\, g ,
\label{eq:scalar-form}
\end{equation}
with \(\lambda\neq0\) because \(B\) is nondegenerate. Hence \(Q\) is definite.
\end{proof}

As an implication of this we have the following, which should be compared
with the first claim of Proposition~\ref{prop:orthogonal}.

\begin{corollary}
\label{cor:no-mixed}
The root systems \(A_3\), \(B_3\) and \(H_3\) admit no mixed chamber: a
nondegenerate indefinite form is never admissible for them. In particular,
every analytic degeneration along which one of these root sets reaches the
light cone through a nondegenerate wall passes through non-admissible
forms. More precisely, if a labelled analytic degeneration of one of these
root systems, with fixed roots, is admissible for every \(t\neq0\), then its
wall \(Q_0\) is semidefinite and every null root lies in the radical of
\(B_0\).
\end{corollary}

\begin{proof}
The first claim is Proposition~\ref{prop:rigidity}. For the second, the forms
\(Q_t\), \(t\neq0\), are definite, so that their limit \(Q_0\) is positive or
negative semidefinite, and it vanishes if the signs on the two sides of the
wall differ. A null vector of a semidefinite form lies in its radical by the
Cauchy--Schwarz inequality, so that the wall is a radical wall and, by
Proposition~\ref{prop:walls}, it carries no idempotents.
\end{proof}

The simplest example is the family \(Q_t=t\,E\), which joins the positive and
the negative definite chambers through the zero form: every root falls into
the radical, and the boundary consists of nilpotent and deferred points only,
exactly as for \(3A_1\) with three null axes. It is worth noting that
Proposition~\ref{prop:rigidity} does not forbid indefinite forms for
reducible systems: the irreducible components may carry definite forms of
different signs, as the componentwise families \eqref{eq:componentwise}
show. This is the
precise difference between the two classes of systems. In a reducible
product, different summands can carry opposite signs; in an irreducible
finite reflection representation, the form cannot be changed in one direction
without changing it in all directions.

\subsection{Light-cone walls in standard coordinates}

Corollary~\ref{cor:no-mixed} does not prevent us from pushing the irreducible
root sets onto the light cone; it only says that the forms we pass through
are not admissible. The standard coordinates provide a natural test. We take
\(A_3=\{\pm e_i\pm e_j\}\), \(B_3=\{\pm e_i,\pm e_i\pm e_j\}\), and \(H_3\)
given by \(\pm e_i\) together with the even permutations of
\(\tfrac12(\pm1,\pm\phi,\pm\phi^{-1})\), where \(\phi\) is the golden ratio,
and we consider the family
\begin{equation}
Q_t=\mathrm{diag}(1,1,t-1),
\label{eq:light-cone-family}
\end{equation}
whose wall \(Q_0=\mathrm{diag}(1,1,-1)\) is nondegenerate of signature
\((2,1)\). For \(A_3\) and \(B_3\), the four directions \(e_1\pm e_3\) and
\(e_2\pm e_3\) are null at the wall, with \(Q_t(e_1\pm e_3)=t\), so that
\eqref{eq:light-cone-family} is a labelled analytic degeneration and its wall
is a light-cone wall. By Proposition~\ref{prop:walls}, idempotents are then
unavoidable, and indeed they dominate the boundary, as shown in
Table~\ref{tab:irreducible}. The deferred pairs are the four diagonal pairs of
the null directions, with point \([1]\).

\begin{table}[h]
\centering
\small
\begin{tabular}{lcccccccc}
\toprule
System & directions & \(N_{\mathrm I}\) & \(N_{\mathrm{II}}\) & \(N_{\mathrm{III}}\) & \(N_{\mathrm{IV}}\) & \(P_{\mathrm I}\) & \(P_{\mathrm{II}}\) & \(P_{\mathrm{III}}\)\\
\midrule
\(A_3\) & 6 & 3 & 14 & 0 & 4 & 2 & 12 & 0\\
\(B_3\) & 9 & 15 & 22 & 4 & 4 & 8 & 12 & 4\\
\bottomrule
\end{tabular}
\caption{This table summarizes the light-cone walls of \(A_3\) and \(B_3\) along the family \(Q_t=\mathrm{diag}(1,1,t-1)\).}
\label{tab:irreducible}
\end{table}

The icosahedral system behaves differently. At \(Q_0=\mathrm{diag}(1,1,-1)\)
no root of \(H_3\) is null: the three even permutations of
\(\tfrac12(1,\phi,\phi^{-1})\) have \(Q_0\)-values \(\phi/2\), \(1/2\) and
\(-1/(2\phi)\), and the coordinate roots have values \(\pm1\). All the
\(120\) pairs of root directions are therefore regular, and the form is not a
wall. Nevertheless, the form is not admissible: for
\(a=\tfrac12(1,\phi,\phi^{-1})\) one finds
\begin{equation}
s^{Q_0}_a(e_1)=e_1-\frac{2}{\phi}\,a=\bigl(\phi^{-2},-1,-\phi^{-2}\bigr),
\label{eq:h3-witness}
\end{equation}
whose Euclidean length is \((1+2\phi^{-4})^{1/2}\neq1\), so that it is not a
root of \(H_3\). Thus \(A_3\) and \(B_3\) exhibit the light-cone failure
through null roots and idempotent strata, while \(H_3\) exhibits the failure
of reflection closure without any null root. Both are visible
manifestations, in coordinates, of the single coordinate-free obstruction of
Proposition~\ref{prop:rigidity}.

These rows should not be read as alternative mixed root systems: they are
diagnostics of non-admissible paths. Even so, they show quite clearly the
difference between the two kinds of walls of Proposition~\ref{prop:walls}. At
the radical walls of the reducible systems, the null roots hide in the radical
and produce only nilpotents; at the light-cone walls of the irreducible
systems, the null roots remain visible to the nondegenerate form and produce
isotropic idempotents, the hallmark of the null cone of split quaternions.

\section{Computational Reproducibility}
\label{sec:reproducibility}

All the statements of this work are proved in the text. The tables, however,
also have an independent computational certificate, which we describe here so
that every number can be checked by the reader. The script
\texttt{spinor\_boundary\_v4.py}, provided as an ancillary file, works in
the Clifford algebra of a diagonal, possibly degenerate, form on \(\R^3\),
realized on the exterior algebra through \eqref{eq:two-vectors}, with
arithmetic at sixty significant digits and a tolerance of \(10^{-40}\). For
every family considered in this work it computes the limiting vectors and the
type of every labelled pair, the boundary point \(p_{ij}\), including the
deferred limits read at first order in \(t\), and it verifies the algebraic
nature of the limit stated in Proposition~\ref{prop:trichotomy}. It then
counts pairs and distinct points, and compares the boundary with the
projective image of the spinorial products at \(t=1\) and \(t=-1\).

The run recorded with the ancillary files verifies the following. The
pair and point counts of Tables~\ref{tab:3a1}, \ref{tab:a1i2}
and~\ref{tab:irreducible}, for \(3A_1\) and for \(A_1\times\Ifam\) with
\(2\leq n\leq20\) at both walls; the projective faithfulness of the axis wall
for \(2\leq n\leq20\) and its failure at the plane wall for \(3\leq n\leq20\);
the cardinality \(4n\), the spinor norms and the closure under
\(N\)-reflections of the induced configurations of
Proposition~\ref{prop:chambers} at \(t=\pm1\); the admissibility of
\(3A_1\) and \(A_1\times\Ifam\) for every componentwise choice of signs; the
brackets \eqref{eq:brackets} at every wall; and the non-admissibility of
\(A_3\), \(B_3\) and \(H_3\) for \(\mathrm{diag}(1,1,-1)\), with the witnesses
discussed in Section~\ref{sec:irreducible}. The command
\begin{center}
\small
\texttt{python spinor\_boundary\_v4.py}
\end{center}
writes a time-stamped directory containing the pair table, the wall counts,
a log and a manifest with the environment (Python~3.11, mpmath~1.3), the hash
of the script, the hashes of all outputs and the list of known limitations.
The computation sees only diagonal families with fixed roots, which are
exactly the families treated in the text.

\section{Conclusions and Future Developments}
\label{sec:conclusions}

In this work we followed Dechant's spinorial induction out of the positive
definite chamber, and we found that, although the ordinary versor picture
breaks at the light cone, the even Clifford algebra still records a rigid,
albeit degenerate, trace of the construction. The projective spinorial boundary always
exists, it splits into regular, idempotent, nilpotent and deferred types, and
at radical walls it is organized by the Wedderburn splitting of the
degenerate even algebra. The reducible rank-three systems extend across
signatures and leave at their walls an explicit picture: for
\(A_1\times\Ifam\), the induced system \(\Ifam\times\Ifam\) survives point by
point at the axis wall, half as rotations and half as translations, in a
Clifford-algebraic incarnation of the Inönü--Wigner contraction, while at the
plane wall the rotations collapse onto the centre of a Heisenberg algebra. The
irreducible systems, on the contrary, admit no mixed chamber at all, and in
this precise sense the exceptional inductions \(A_3\to D_4\), \(B_3\to F_4\)
and \(H_3\to H_4\) are not signature-free miracles but genuine phenomena of
positive definite geometry. It is mesmerizing how a single Clifford identity,
\((\alpha\beta)^2=2B(\alpha,\beta)\alpha\beta\), suffices to organize the
whole boundary.

It would be then definitely interesting to continue this investigation in
three directions. The first is the study of the deferred limits for paths in
which distinct labelled roots converge to the same null line, which do not
occur in the orthogonal families considered here but do occur for generic
paths, and which should reveal a finer incidence geometry at the light cone.
The second is the comparison with Lorentzian and hyperbolic reflection
groups, where the light cone is not a pathology but part of the natural
geometry, and where the limit roots of infinite Coxeter groups accumulate
exactly on the isotropic cone \cite{Vinberg1971,HohlwegLabbeRipoll}: one may
ask whether the spinorial boundary of a sequence of finite dihedral
subsystems reproduces, in the even Clifford algebra, the limit set of the
infinite group. The third is the extension to higher rank and to the full
eight-dimensional Clifford algebra of three-space, in which Dechant obtains \(E_8\) from
the spinors of the icosahedron \cite{Dechant2016,Dechant2017}. All in all,
the present work gives the rank-three algebraic boundary of spinorial
induction, while the next steps of our investigation will clearly include the
question of whether this boundary is the shadow of a richer indefinite
reflection geometry.

\section*{Use of Generative AI}

This draft was developed, checked and polished with the aid of Claude Opus 5.6 following the specific requests of the Author.

\end{document}